\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,calc,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Finite saturation along a facet normal in quadratic screening}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Finite saturation along a facet normal\\[3pt]in quadratic screening\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
For quadratic screening on a polytope with a positive Lipschitz density, we translate the market along the inward normal of a facet. After a finite threshold each further translation adds an explicit affine function to the optimal utility. Every interior type then participates. The threshold can be chosen uniformly over compact sets of tangential translations. The proof excludes concentration along the rim of the facet and iterates an energy estimate in shrinking strips.
\end{abstract}
\section{Finite saturation}
Let $D$ be the interior of a bounded full-dimensional polytope in
$\mathbb R^n$, $n\ge2$. Let $f$ be a Lipschitz probability density
on $\bar D$, bounded below by a positive constant. In the quadratic
screening model of Rochet and Choné \cite{RC}, with unrestricted
product vectors and translation $z$, the utility $v_z$ minimizes
\[
 I_z(v)=\int_D \left(\tfrac12|\nabla v-z-y|^2+v\right) f(y)\,dy
\]
over nonnegative convex functions in $H^1(D)$. Write
$Q(z)=\int_D\nabla v_z f$ and $x(z)=Q(z)-z$. Fix a unit vector $h$,
let $c=\min_{\bar D} h\cdot y$, $d(y)=h\cdot y-c$, and suppose
$F=\bar D\cap\{d=0\}$ is a facet. Put $z=b+th$ with $b\perp h$.

\medskip\noindent\textbf{Theorem.}
For $b$ in any fixed compact set there is a finite common $T$ such that
for every $t\ge T$,
\[
 x(z)\in F,\qquad v_{z+sh}=v_z+s d,\qquad Q(z+sh)=Q(z)+s h
 \quad (s\ge0).
\]
In particular every interior type has positive utility for $t>T$.

O'Brien \cite{OB} proves vanishing of the excluded fraction in a
seller's market limit. The conclusion here is an exact translation
law after a finite threshold under the facet hypothesis. McCann,
Rankin and Zhang \cite[Theorem 1.1 and Appendix A]{MRZ} give the
geometric alternative and a convex order description in the uniform
case. The contact-point argument below is included to handle a
variable density. We make no assertion for a direction exposing only
a lower-dimensional face.

\section{The contact point}
The feasible cone is convex and strongly closed in $H^1$ by the
distributional convexity criterion. The quadratic term bounds the
gradient of a minimizing sequence and nonnegativity bounds its mean,
so Poincaré and weak compactness give existence. Strict convexity
in the gradient gives uniqueness up to constants, and the linear
term fixes the constant.

The minimizer has a Lipschitz representative on $\bar D$. Indeed
maximizing the integral of $(z+y)\cdot\nabla v-|\nabla v|^2/2-v$
is equivalent. A supporting plane $p\cdot y+a$ at an interior point
gives the constant profit $z\cdot p-|p|^2/2-a$ there. Retain only
supporting planes with nonnegative profit and include zero.
Their slopes are bounded by $2\sup_D|z+y|$ by nonnegative utility
at contact, and their intercepts are bounded as well. The upper
envelope is feasible and Lipschitz. At its differentiability points
an active plane from the compact closure gives nonnegative profit.
Where it agrees with the old utility the two gradients agree almost
everywhere. Where it is smaller the old profit was negative almost
everywhere. Uniqueness proves the assertion.

Set $x=x(z)$. The linear first variation
\[
 L_z(\phi)=\int_D \big((\nabla v_z-z-y)\cdot\nabla\phi+\phi\big) f
\]
is nonnegative on the cone and vanishes on $v_z$. On affine
functions $P$ it equals $P(x)$, so $x\in\bar D$ by separation.
Subtracting a supporting plane at $x$ from any convex Lipschitz
function $\phi$ gives $L_z(\phi)\ge\phi(x)$. At a boundary point
one may take a limit of interior supporting planes with bounded
slopes. In particular $v_z(x)=0$. If $d(x)=0$, the feasible candidate
$v_z+s d$ has the same first variation at $z+sh$ and pairs to zero
with it. This proves the translation law once saturation holds.

\section{Excluding the edges of the facet}
Write $W_{b,t}=v_{b+th}-td$. It minimizes $I_b$ among convex
$W\ge-td$. For $t\ge0$ the competitor zero and the nonnegative
trace on $F$ give a uniform $H^1$ bound for bounded $b$.
Indeed trace continuity and Poincaré applied after subtraction of
the weighted mean yield $\int_D W f\ge-C\|\nabla W\|_2$.
There is also a uniform pointwise lower bound $W\ge-M$.
The $L^2$ bound gives a uniform upper bound on a fixed interior
ball by convexity and averaging on a slightly larger ball.
An arbitrarily low value anywhere on the closure would therefore
force arbitrarily negative values on the ball of midpoints with
this fixed ball, contradicting the same $L^2$ bound.

Suppose saturation fails along $t_j\to\infty$, $b_j\to b$.
Write $W_j=W_{b_j,t_j}$ and $x_j=x(b_j+t_jh)$. The gradients
converge strongly in $L^2$. For fixed $b$ the classes are nested,
and for $0\le s\le t$ strong convexity gives
\[
 \tfrac12\|\nabla W_{b,s}-\nabla W_{b,t}\|_{L^2(f)}^2
 \le I_b(W_{b,s})-I_b(W_{b,t}).
\]
The right side tends to zero as both parameters tend to infinity.
Testing the two minimizers at the same $t$ against one another
bounds the change in gradient norm by $|b_j-b|$.

Since $W_j(x_j)=-t_j d(x_j)$, a subsequential limit $x_*$ lies
on $F$. If it lies on another facet of inward distance $d_2$,
use $\phi_r=(1-(d+d_2)/r)_+$. Its support has volume $O(r^2)$
by independence of the normals. Its gradient has bounded $L^2$
norm. The contact inequality gives
\[
 1\le\lim_j\int_D\big((\nabla W_j-b_j-y)\cdot\nabla\phi_r+\phi_r\big)f.
\]
The right side tends to zero as $r\downarrow0$ by strong convergence
first and absolute continuity of the limiting squared norm.
Thus after passage to the subsequence the distances of $x_j$
to every other facet plane exceed a fixed $\eta>0$.

\section{A shrinking strip}
Suppress $j$, and for $0<s<t$ set
\[
 w=(-sd-W)_+,\quad E=\{w>0\}\cap D,\quad H=\max_{\bar D} w,
 \qquad \delta_s=\sup_E d\le M/s .
\]
Here $w(x)>0$ by failure of saturation, where $x=x_j$. In particular
$|E|>0$. Testing with $\max(W,-sd)$ and integrating by parts yields
\[
 \int_D f|\nabla w|^2
 \le\int_D f\big((-sh-b_j-y)\cdot\nabla w+w\big)
 \le C(1+s)H|E|.
\]
For the last bound the interior divergence is bounded by $C(1+s)$.
On $F$ the trace of $w$ vanishes. On each remaining facet the part
with positive trace spans a cone to $x$ of height at least $\eta$
inside the closure of $E$. This bounds its area by $n|E|/\eta$.

Let $x_H$ maximize $w$. On $x/2+x_H/4+E/4$, of volume $4^{-n}|E|$,
we have $w\ge H/4$ by concavity of $-sd-W$. All other facet planes
are at distance at least $\eta/2$. If $M/s<\eta/4$, moving along
$-h$ reaches $F$ without hitting another facet. On these normal
lines Cauchy--Schwarz from the zero trace gives, after integration
over the strip of depth $\delta_s$,
\[
 H^2|E|\le C\delta_s^2\int_D|\nabla w|^2,\qquad
 H\le C_0(1+s)\delta_s^2 .
\]
Choose $C_0>0$ uniformly. Increase $s$ to
$s'=s+2C_0(1+s)\delta_s$. Whenever $s'<t$, a point remaining in
the new set satisfies $(s'-s)d<w\le H$, so
$\delta_{s'}\le\delta_s/2$.

Choose a fixed large $s_0$ with $M/s_0<\eta/4$ and
$4C_0M/s_0\le1$. For $a=C_0\delta_s\le1/4$,
$(1+2a)(1+4a)\le1+8a$. Hence
$(1+s)(1+8C_0\delta_s)$ is nonincreasing in the iteration.
In detail, even before testing $s'<t$, the next $1+s'$ is
bounded by the current expression. For $t$ larger than
$(1+s_0)(1+8C_0M/s_0)$ all successive steps are therefore allowed.
This contradicts $0<d(x)\le\delta_s\to0$. The compactness
argument proves the uniform threshold. \hfill$\square$

\section*{Verification and provenance}
\begingroup\small
Lean checks the depth reduction and the inductive bound on the cutoff parameter. Python checks both on rational data and tests the translation law in a one-dimensional example. The variational estimates and compactness argument are not formalized.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/08-\%E5\%A4\%9A\%E7\%BB\%B4\%E7\%AD\%9B\%E9\%80\%89\%E4\%B8\%AD\%E7\%9A\%84\%E5\%8F\%82\%E4\%B8\%8E\%E8\%BE\%B9\%E7\%95\%8C\%E3\%80\%81\%E5\%88\%A9\%E6\%B6\%A6\%E5\%8F\%8D\%E6\%BC\%94\%E4\%B8\%8E\%E5\%87\%B8\%E9\%9A\%9C\%E7\%A2\%8D\%E8\%83\%BD\%E9\%87\%8F.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. No external peer review is claimed.\par\endgroup

\end{document}